\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype}
\usepackage[width=158mm,height=238mm,includeheadfoot]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,73,137}
\definecolor{citegreen}{RGB}{0,101,70}
\usepackage[pdfusetitle,colorlinks,linkcolor=linkblue,citecolor=citegreen,urlcolor=linkblue]{hyperref}

\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Vh}{\widehat V}
\newcommand{\cb}{\overline c}
\newcommand{\eps}{\varepsilon}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}

\title[A counterexample to Froese's conjecture]{A counterexample to Froese's conjecture on the distribution of resonances in one dimension}
\author{Pavel Gubkin}
\address{Pavel Gubkin. Mathematical Institute, University of Bonn, Endenicher Allee 60, 53115 Bonn, Germany}
\email{gubkin@math.uni-bonn.de, gubkin.pv@yandex.ru}
\subjclass[2020]{Primary 34L25, 47A40. Secondary 30D15}
\keywords{Schr\"odinger operator, scattering resonances, Jost function, completely regular growth}

\begin{document}
\begin{abstract}
We disprove Froese's conjecture~\cite{Froese} on the angular distribution of resonances
of the Schr\"odinger operator on the line. For the potential
$V(x)=e^{-x^2}\cos(2x^2)$ we find a sector about the negative imaginary
axis containing only finitely many resonances. In the same sector the
function $1+\Vh(2k)\Vh(-2k)$ has $4r^2/(5\pi)+O(1)$ zeros of modulus
less than $r$.
\end{abstract}
\maketitle

\section{Introduction and main results}

\subsection{Froese's conjecture}
Consider the Schr\"odinger operator
\[
  H_V=-\frac{d^2}{dx^2}+V,\qquad \operatorname{dom} H_V=H^2(\R),
\]
in $L^2(\R)$. We assume that $V$ is real and superexponentially
decreasing, i.e., for every $a>0$ there is $C_a$ such that
$|V(x)|\le C_a e^{-a|x|}$, $x\in\R$. In particular, its Fourier transform
\[
  \Vh(\zeta)=\int_\R e^{-i\zeta x}V(x)\,dx,\qquad \zeta\in\C,
\]
is an entire function.

Put $u=(\sgn V)|V|^{1/2}$, $v=|V|^{1/2}$. Following Froese \cite{Froese},
we call the poles of the meromorphic continuation of
$u(H_V-k^2)^{-1}v$ from $\Im k>0$ resonances. In the open lower
half-plane they coincide with the zeros of the Fredholm determinant
\begin{equation}\label{eq:D}
  D(k)=\det(I+K(k)),
\end{equation}
where $K(k)$, $k\ne0$, is the integral operator in $L^2(\R)$ with kernel
\[
  K(k;x,y)=\frac{i}{2k}\,u(x)e^{ik|x-y|}v(y).
\]
Indeed, $K(k)$ is analytic with values in the trace class away from the
origin, see Lemma~3.1 in \cite{Froese}, and the resolvent identity gives
$u(H_V-k^2)^{-1}v=I-(I+K(k))^{-1}$. The resonances are also the zeros
in the open lower half-plane of the Jost function $w(k)=2ikD(k)$, the
Wronskian of the Jost solutions, see the remark at the end of
Section~\ref{sec:fredholm}. We count zeros with multiplicity.

For $-\pi<\alpha<\beta<0$ let $n(r,\alpha,\beta)$ and
$n_\Phi(r,\alpha,\beta)$ be the numbers of zeros of $D$ and
\begin{equation}\label{eq:Phi}
  \Phi_V(k)=1+\Vh(2k)\Vh(-2k),
\end{equation}
respectively, in the sector $\{te^{i\theta}:0<t<r,\ \alpha<\theta<\beta\}$.
Froese conjectured that the two sets of zeros have the same asymptotic
angular distribution if $\Vh$ is of completely regular growth. In
particular, for $\Vh$ of order $\rho>0$, normal type and completely
regular growth, one should have
\begin{equation}\label{eq:prediction}
  n(r,\alpha,\beta)-n_\Phi(r,\alpha,\beta)=o(r^\rho),\qquad r\to\infty,
\end{equation}
whenever $\alpha,\beta$ are continuity points of the angular distribution
of the zeros of $\Phi_V$. See Conjecture~1.2 in \cite{Froese} and
Conjecture~1.8 in \cite{Backus}. We recall the definitions in
Section~\ref{sec:fourier}.

\subsection{An oscillatory Gaussian}
Froese proved his conjecture under an additional assumption on $V$
which holds, in particular, for $V(x)=e^{-ax^2}$, $a>0$, see
Theorem~1.3 and Hypothesis~5.1 in \cite{Froese}. We will consider
\begin{equation}\label{eq:V}
 V(x)=e^{-x^2}\cos(2x^2)
     =\tfrac12\big(e^{-cx^2}+e^{-\cb x^2}\big),\qquad c=1+2i.
\end{equation}
Fix $0<\eps<\arctan(1/3)$ and put
\[
 \theta_\pm=-\frac{\pi}{2}\pm\eps,\qquad
 S_\eps=\{k\ne0:\theta_-\le\arg k\le\theta_+\}.
\]

\begin{thm}\label{thm:Phi}
Let $V$ be given by \eqref{eq:V}. Then $\Vh$ has order two, normal type
and completely regular growth. The angles $\theta_\pm$ are continuity
points of the angular distribution of the zeros of $\Phi_V$ and
\begin{equation}\label{eq:count}
 n_\Phi(r,\theta_-,\theta_+)=\frac{4}{5\pi}r^2+O(1),\qquad r\to\infty.
\end{equation}
\end{thm}

\begin{thm}\label{thm:D}
For the potential \eqref{eq:V} we have
\begin{equation}\label{eq:main}
 D(k)=\frac{\pi}{800k^6}e^{-k^2}\big(1+O(|k|^{-1})\big),
 \qquad |k|\to\infty,
\end{equation}
uniformly in $S_\eps$. In particular, $n(r,\theta_-,\theta_+)=O(1)$.
\end{thm}

Combining the two theorems, we get
\[
 \lim_{r\to\infty}
 \frac{n_\Phi(r,\theta_-,\theta_+)-n(r,\theta_-,\theta_+)}{r^2}
 =\frac4{5\pi}.
\]
Thus \eqref{eq:prediction} fails for a real even potential of
Gaussian decay.

\subsection{AI Disclosure}
OpenAI's GPT-6 Astra found the counterexample presented here in
mid-October 2026, in response to a prompt asking it to prove Froese's
conjecture for a class of oscillatory potentials. The author subsequently
revised the proof with assistance from AI models. OpenAI's GPT-6.3 Astra
drafted the current version of the manuscript. Anthropic's Claude
Opus~5.6 formalized Theorems~\ref{thm:Phi} and~\ref{thm:D}, and with
them the failure of \eqref{eq:prediction}, in Lean~4 with
Mathlib, see~\cite{Formalization}.

\section{The Fourier transform and the zeros of \texorpdfstring{$\Phi_V$}{the comparison function}}\label{sec:fourier}

\subsection{Completely regular growth}
Let $F$ be a nonconstant entire function and put $M_F(r)=\max_{|z|=r}|F(z)|$.
Recall that the order $\rho$ and type $\tau$ of $F$ are given by
\[
  \rho=\limsup_{r\to\infty}\frac{\log\log M_F(r)}{\log r},\qquad
  \tau=\limsup_{r\to\infty}\frac{\log M_F(r)}{r^\rho}
  \quad (0<\rho<\infty).
\]
A function of normal type, $0<\tau<\infty$, has completely regular
growth if
\[
 r^{-\rho}\log|F(re^{i\theta})|\longrightarrow h_F(\theta)
 \quad\text{as }r\to\infty,\quad r\notin E,
\]
uniformly in $\theta$, where $|E\cap(0,R)|=o(R)$ and $h_F$ is the
indicator of $F$, i.e., the upper limit of the left-hand side over
all radii. By Levin's theorem \cite[Ch.~III, \S3]{Levin}, the measures
$r^{-\rho}\sum_{0<|z|<r,\,F(z)=0}\delta_{\arg z}$ then converge weakly
on the circle. Their limit is the asymptotic angular distribution of
the zeros of $F$. Its continuity points are the angles at which it has
no atom.

The following lemma treats the directions in which the leading
exponentials can cancel.

\begin{lemma}\label{lem:sum}
Let $G(z)=\sum_{j=1}^m a_j e^{b_jz}$, where $m=2$ or $3$, the $a_j$
are nonzero and the $b_j$ are distinct. If $m=3$, assume that the $b_j$
are not collinear. Then $G(\zeta^2)$ has completely regular growth of
order two with indicator
\[
  h(\theta)=\max_j\Re(b_j e^{2i\theta}).
\]
\end{lemma}

\begin{proof}
For each pair $j\ne l$ denote by $Z_{jl}$ the zeros of
$a_je^{b_jz}+a_le^{b_lz}$. They form an arithmetic progression in
$\C$. We have
\begin{equation}\label{eq:pair}
 |a_je^{b_jz}+a_le^{b_lz}|
 \ge C\max\{|e^{b_jz}|,|e^{b_lz}|\}
       \min\{1,\dist(z,Z_{jl})\}
\end{equation}
with $C>0$. Indeed, dividing by the first summand reduces the estimate
to the corresponding one for $1-e^w$. For $|\Re w|\ge1$ it follows by
the triangle inequality. In $|\Re w|\le1$ it follows by periodicity
and simplicity of the zeros $2\pi i n$, $n\in\Z$.

For every $z_0$ in the union of the $Z_{jl}$ discard the radii $r>0$
such that
\[
 \big|r^2-|z_0|\big|<(1+|z_0|)^{-1}.
\]
The discarded set has finite length since the intervals have length
$O(|z_0|^{-3/2})$ as $|z_0|\to\infty$. On each remaining circle
$|z|=r^2$, $r\ge1$, the distance to every $Z_{jl}$ is at least
$(2+r^2)^{-1}$.

Take $z=r^2e^{2i\theta}$ and use \eqref{eq:pair} for the two largest
values of $\Re(b_jz)$. If $m=3$, the smallest value is at most
$r^2(h(\theta)-\eta)$ for some $\eta>0$ independent of $\theta$.
Indeed, equality of all three projections would imply collinearity,
and the circle is compact. Thus, outside the discarded set,
\[
 \log |G(r^2e^{2i\theta})|=r^2 h(\theta)+O(\log r)
\]
uniformly in $\theta$. The upper bound $r^2h(\theta)+O(1)$ holds for
all radii, and $\max h=\max_j |b_j|>0$. This proves the lemma.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:Phi}}
Clearly, $|V(x)|\le e^{-x^2}\le e^{a^2/4-a|x|}$ for every $a>0$.
Taking the Fourier transform in \eqref{eq:V}, we obtain
\begin{align}
 \Vh(\zeta)
 &=\frac{\sqrt\pi}{2}\left(
   \frac{e^{-\zeta^2/(4c)}}{\sqrt c}
  +\frac{e^{-\zeta^2/(4\cb)}}{\sqrt{\cb}}\right)\notag\\
 &=A_0 e^{-\zeta^2/20}\cos\left(\frac{\zeta^2}{10}-\gamma\right),
 \qquad A_0=\frac{\sqrt\pi}{5^{1/4}},\quad
 \gamma=\frac{\arg c}{2}.\label{eq:transform}
\end{align}
Here and below we take principal square roots. Lemma~\ref{lem:sum}
gives
\[
 h_{\Vh}(\theta)=\frac{-\cos 2\theta+2|\sin 2\theta|}{20},
 \qquad \tau=\max h_{\Vh}=\frac{1}{4\sqrt5}.
\]
Since $V$ is even, $\Phi_V=(\Vh(2k)-i)(\Vh(2k)+i)$. In each factor
the exponents have coefficients $0,-1/c,-1/\cb$, which are not
collinear. Applying the lemma to both factors and taking the union
of the exceptional sets, we see that $\Phi_V$ has completely regular
growth of order two and $h_{\Phi_V}=2\max\{0,4h_{\Vh}\}$.

To obtain the bounded remainder in \eqref{eq:count} we locate the zeros
directly. The change of variable $z=-k^2/5$ maps $S_\eps$ one-to-one
onto $|\arg z|\le2\eps$, $z\ne0$, preserving multiplicities. By
\eqref{eq:transform} the two equations $\Vh(2k)=\pm i$ become
\begin{equation}\label{eq:cos}
  \cos(2z+\gamma)=\pm i A_0^{-1}e^{-z}.
\end{equation}
Put $z_n=(\pi(n+1/2)-\gamma)/2$, $n\in\Z$. For every $z\in\C$ we have
\[
 |\cos(2z+\gamma)|\ge\frac4\pi\min_{n\in\Z}|z-z_n|.
\]
Indeed, choose a nearest $z_n$ and write $u+iv=2(z-z_n)$. Then
$|u|\le\pi/2$ and $|\sin(u+iv)|^2=\sin^2u+\sinh^2v\ge4u^2/\pi^2+v^2$.

Since $\Re z\ge |z|\cos 2\eps$, every sufficiently large solution of
\eqref{eq:cos} in this sector lies in one of the disks
$|z-z_n|<1/10$ with $n$ large and positive. Conversely, all such disks
lie inside the sector, and on their boundaries
\[
  A_0^{-1}|e^{-z}|\le A_0^{-1}e^{-z_n+1/10}
  <\frac{2}{5\pi}\le|\cos(2z+\gamma)|.
\]
By Rouch\'e's theorem each disk contains one simple solution for each
sign. The spacing of the centers is $\pi/2$, so only a bounded number
of disks can meet the circle $|z|=r^2/5$. Hence
\[
 n_\Phi(r,\theta_-,\theta_+)
 =2\,\#\{n\ge0:z_n<r^2/5\}+O(1)
 =\frac{4r^2}{5\pi}+O(1).
\]
The arguments of the zeros in $S_\eps$ tend to $-\pi/2$ as their
moduli tend to infinity. Applying this also with a slightly larger
$\eps$, we see that both boundary angles are continuity points.
\qed

\begin{remark}
Hypothesis~5.1(ii) in \cite{Froese} requires, for $\rho=2$, that
$|\Vh(\zeta)|\le e^{b|\Im\zeta|}$ in $|\arg\zeta|\le\pi/4$ for some
$b>0$. In our case $h_{\Vh}(\pi/6)=(\sqrt3-1/2)/20>0$.
\end{remark}

\section{Asymptotics of the Fredholm determinant}\label{sec:fredholm}

Throughout this section we write $\lambda=ik=re^{i\delta}$,
$|\delta|\le\eps$, and $\sigma=\Re\lambda$. Set
\[
  \mu=\frac{\cos 2\eps+2\sin 2\eps}{5},\qquad
  \nu=\frac{\cos 2\eps}{2}.
\]
For $q\in\{c,\cb\}$ we have
\begin{equation}\label{eq:rates}
 \Re\frac{\lambda^2}{q}\le\mu r^2,\qquad
 \Re\frac{\lambda^2}{2}\ge\nu r^2,\qquad
 \max\{\mu,1/3\}<\nu.
\end{equation}
Indeed, $\Re(\lambda^2/q)=r^2(\cos 2\delta\pm2\sin 2\delta)/5$.
The maxima occur at $\delta=\pm\eps$, respectively, since
$\tan 2\eps<3/4$. The same inequality gives $\mu<\nu$ and $\nu>2/5$.
All estimates are uniform in $S_\eps$ for fixed $\eps$ as $r\to\infty$.

\subsection{A rank-two perturbation}
Following Section~3 in \cite{Froese}, we compare $K(k)$ with
$L=K(-k)$. The latter has kernel
\[
 L(x,y)=\frac{1}{2\lambda}u(x)e^{-\lambda|x-y|}v(y).
\]
We have $\|L\|_1=O(r^{-1})$ in trace norm. Indeed, the Fourier
representation of the free resolvent expresses $L$ as an integral
of rank-one operators and gives
\[
 \|L\|_1\le\frac{\|u\|_2\|v\|_2}{2\pi}
 \int_\R\frac{d\xi}{|\xi^2+\lambda^2|}=O(r^{-1}),
\]
since $\Re\lambda^2\ge r^2\cos 2\eps$. In particular $I+L$ is
invertible for large $r$ and $D(-k)=1+O(r^{-1})$.

For $a,b\in\{1,-1\}$ put
\[
 u_a(x)=u(x)e^{a\lambda x},\qquad v_b(x)=v(x)e^{b\lambda x},
 \qquad T_{ab}=\int_\R v_b(x)\,[(I+L)^{-1}u_a](x)\,dx .
\]
By evenness, $T_{ab}=T_{-a,-b}$. Put $A(k)=T_{1,-1}$ and
$B(k)=T_{1,1}$. We have
\[
 K(k;x,y)-L(x,y)
 =-\frac{u_1(x)v_{-1}(y)+u_{-1}(x)v_1(y)}{2\lambda}.
\]
Factoring out $I+L$ and using $\det(I+XY)=\det(I+YX)$, we get
\begin{equation}\label{eq:ranktwo}
 \frac{D(k)}{D(-k)}
 =\det\left(I-\frac{1}{2\lambda}
 \begin{pmatrix} A(k)&B(k)\\ B(k)&A(k)\end{pmatrix}\right)
 =\left(1-\frac{A(k)}{2\lambda}\right)^2-\frac{B(k)^2}{4\lambda^2}.
\end{equation}

\begin{lemma}\label{lem:amplitude}
Put $U(k)=\int_\R e^{2\lambda x}V(x)\int_x^\infty V(y)\,dy\,dx$.
Then $A(k)=O(1)$ and
\begin{equation}\label{eq:B}
 B(k)=\Vh(2k)-\frac{U(k)}{\lambda}
        +O\big(r^{-2}e^{\sigma^2/3}\big).
\end{equation}
\end{lemma}

\begin{proof}
Expand $(I+L)^{-1}$ in a Neumann series. The term in $T_{ab}$ of degree
$m\ge1$ in $V$ is
\begin{equation}\label{eq:born}
 \frac{(-1)^{m-1}}{(2\lambda)^{m-1}}
 \int_{\R^m} \exp\left(\lambda\left[
 b x_1+a x_m-\sum_{j=1}^{m-1}|x_j-x_{j+1}|\right]\right)
 \prod_{j=1}^m V(x_j)\,dx_1\cdots dx_m .
\end{equation}
For $A(k)$ the expression in brackets is nonpositive. Thus the series
is bounded in modulus by $\sum_{m\ge1}\|V\|_1^m/(2r)^{m-1}=O(1)$.

For $B(k)$ the first term is $\Vh(-2k)=\Vh(2k)$. The second is
\[
 -\frac{1}{2\lambda}\int_{\R^2}e^{2\lambda\min(x,y)}
                    V(x)V(y)\,dx\,dy=-\frac{U(k)}{\lambda}.
\]
To estimate the remaining terms, observe that for every $1\le l\le m$,
\[
 \sum_{j=1}^{m-1}|x_j-x_{j+1}|
 \ge |x_1-x_l|+|x_m-x_l|\ge x_1+x_m-2x_l.
\]
Thus for $m\ge3$ the expression in brackets in \eqref{eq:born} is at most
$2\min_j x_j\le 2(x_1+x_2+x_3)/3$. Using $|V(x)|\le e^{-x^2}$ in
these three variables, we bound the integral in \eqref{eq:born} by
\[
 \left(\int_\R e^{2\sigma x/3-x^2}\,dx\right)^3\|V\|_1^{m-3}
 =\pi^{3/2}e^{\sigma^2/3}\|V\|_1^{m-3}.
\]
Summing the geometric series gives \eqref{eq:B}.
\end{proof}

\subsection{The quadratic term}
The contribution of the mixed products of the two Gaussians in
\eqref{eq:V} determines the asymptotics of $U$.

\begin{lemma}\label{lem:gauss}
For $U$ defined in Lemma~\ref{lem:amplitude} we have
\begin{equation}\label{eq:U}
 U(k)
 =\frac{\sqrt{\pi/2}}{10\lambda}\,e^{\lambda^2/2}
   \big(1+O(r^{-2})\big).
\end{equation}
\end{lemma}

\begin{proof}
Put $y=x+s$ and use \eqref{eq:V}. Since the integrals converge
absolutely, we can integrate first in $x$ over the whole line. The
Gaussian integral gives
\begin{align*}
 4U(k)
 &=\sum_{p,q\in\{c,\cb\}}\int_0^\infty\!\int_\R
 e^{2\lambda x-px^2-q(x+s)^2}\,dx\,ds\\
 &=\sum_{p,q\in\{c,\cb\}}\sqrt{\frac{\pi}{p+q}}\,
 e^{\lambda^2/(p+q)}
 \int_0^\infty
 \exp\left(-\frac{2\lambda q}{p+q}s-\frac{pq}{p+q}s^2\right)\,ds.
\end{align*}
For $p=q$ the last integrand has modulus $e^{-\sigma s-s^2/2}$.
By \eqref{eq:rates} the two corresponding terms are
$O(r^{-1}e^{\mu r^2/2})$.

For $p\ne q$ we have $p+q=2$ and $pq=5$. Put
$d=\cos\eps-2\sin\eps>0$. Since $\Re(\lambda q)\ge dr$, we have
\[
 \left|\int_0^\infty e^{-\lambda qs-5s^2/2}\,ds
       -\frac{1}{\lambda q}\right|
 \le\frac52\int_0^\infty s^2e^{-drs}\,ds=O(r^{-3}).
\]
The two mixed terms in $4U(k)$ therefore add up to
\[
 \sqrt{\frac{\pi}{2}}\,e^{\lambda^2/2}
 \left(\frac{1}{\lambda}\left(\frac1c+\frac1{\cb}\right)
       +O(r^{-3})\right).
\]
Since $1/c+1/\cb=2/5$ and $\mu/2<\nu$, this proves \eqref{eq:U}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
By \eqref{eq:transform} and \eqref{eq:rates},
$|\Vh(2k)|\le C e^{\mu r^2}$. Since $\max\{\mu,1/3\}<\nu$,
both this bound and the error in \eqref{eq:B} are exponentially small
compared with $r^{-2}|e^{\lambda^2/2}|$. Lemmas~\ref{lem:amplitude}
and~\ref{lem:gauss} give
\[
 B(k)=-\frac{\sqrt{\pi/2}}{10\lambda^2}e^{\lambda^2/2}
        \big(1+O(r^{-2})\big).
\]
In particular $|B(k)/\lambda|$ tends to infinity exponentially.
Substituting in \eqref{eq:ranktwo} and using $D(-k)=1+O(r^{-1})$,
we obtain
\[
 D(k)=-\frac{\pi}{800\lambda^6}e^{\lambda^2}
       \big(1+O(r^{-1})\big)
     =\frac{\pi}{800k^6}e^{-k^2}\big(1+O(r^{-1})\big).
\]
Thus $D$ has no zeros of sufficiently large modulus in $S_\eps$.
Since $D$ is meromorphic at zero (the residue of $K$ has rank one),
the sector contains only finitely many zeros of $D$.
\end{proof}

\begin{remark}
Let $f_\pm(x,k)$ be the Jost solutions of $-f''+Vf=k^2f$,
normalized for $\Im k>0$ by
$f_\pm(x,k)=e^{\pm ikx}(1+o(1))$ as $x\to\pm\infty$. Write
\[
  w(k)=W(f_-(\cdot,k),f_+(\cdot,k)),\qquad W(f,g)=fg'-f'g.
\]
The Jost--Pais identity gives $w(k)=2ikD(k)$. Indeed, for $\Im k>0$,
Theorem~5.4(ii) in \cite{GLM} gives
$\det_2(I+K(k))=e^{\Vh(0)/(2ik)}w(k)/(2ik)$.
Since $\tr K(k)=i\Vh(0)/(2k)$ by Fourier inversion of the free
resolvent and $\det_2(I+K)=e^{-\tr K}\det(I+K)$, the exponential
factors cancel. Thus $2ikD(k)$ continues $w$ to $k\ne0$.

Thus, uniformly in $S_\eps$, Theorem~\ref{thm:D} gives
\[
 w(k)=\frac{i\pi}{400k^5}e^{-k^2}\big(1+O(|k|^{-1})\big),
 \qquad |k|\to\infty .
\]
\end{remark}

\end{document}